\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Nset}{\mathcal{N}}
\newcommand{\ord}{\operatorname{ord}}

\hypersetup{pdftitle={Rational fractions of an elliptic period in the deflection of light},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Rational fractions of an elliptic period]{Rational fractions of an elliptic period in the deflection of light}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
When a spherically symmetric charged body scatters light, the integral from infinity to the turning point traces an arc of a real oval on an elliptic curve. If the normalised squares of the charge and the reciprocal impact parameter are rational, the fraction of the period traced by this arc can take exactly seventeen rational values. For each value, the rational points are dense on the corresponding real level curve. In the uncharged case only one third remains. If we require the normalised parameters themselves to be rational before squaring, density persists at level $3/8$ and level $1/3$ disappears. We obtain the classification by taking the initial point of the arc as the origin and studying the double of the turning point on a rational model.
\end{abstract}
\maketitle
\section{The problem and the classification}
In units with $G=c=1$, let $M>0$ be the mass, $Q$ the charge, $b>0$ the impact parameter and $r$ the areal radius. Write
\[
 s=\frac{Q^2}{4M^2},\qquad w=\frac{4M^2}{b^2},\qquad
 x=\frac{2M}{r},\qquad f(x)=w-x^2+x^3-sx^4.
\]
The ray satisfies $(dx/d\varphi)^2=f(x)$ in its plane \cite{SS,S}. We consider $0\le s\le 1/4$ and $0<w<w_c(s)$, where $w_c=U_s(x_c)$ is the capture threshold, $U_s(x)=x^2-x^3+sx^4$ and $x_c=4/(3+\sqrt{9-32s})$. Let $-\ell<0<\rho$ be the roots immediately to either side of zero. Taking the positive square root, put
\begin{equation}\label{eq:def}
 H=\int_0^\rho\frac{dx}{\sqrt{f(x)}},\qquad
 \Omega=2\int_{-\ell}^\rho\frac{dx}{\sqrt{f(x)}},\qquad R=\frac H\Omega .
\end{equation}
The deflection angle is $\alpha=2H-\pi$. The complete oval includes $x<0$, outside the physical arc. Rationality of $R$ describes an arc on the auxiliary curve and does not imply that the trajectory closes in space.

\begin{thm}\label{thm:main}
As rational pairs $(s,w)$ vary in the region above, the rational values of $R$ form the following set of seventeen elements
\begin{equation}\label{eq:list}
 \left\{\frac{a}{2N}: N\in\Nset,\ N/2<a<N,\
 a\in\mathbb Z,\ \gcd(a,N)=1\right\},
 \quad \Nset=\{3,4,5,6,7,8,9,10,12\}.
\end{equation}
For each value on this list, rational pairs are dense on its real graph $w=w(s)$, even if all approximating pairs must satisfy $0<s<1/4$. If $s=0$ and $w$ is rational, only $w=1/8$ gives a rational fraction, namely $R=1/3$. If $s=1/4$, no admissible rational $w$ gives a rational value of $R$. For algebraic parameters every irrational value of $R$ is transcendental.
\end{thm}

Gibbons and Vyska \cite{GV} applied the Weierstrass addition law to null geodesics. Sasaki and Suzuki \cite{SS} and Sasaki \cite{S} developed the Picard--Fuchs equations for the open integral and the periods. The arithmetic question here depends on the two marked endpoints. The period also allows us to compare the parameters of this problem with the level-six parameters of \cite{PG02,PG09}. The distinction between null scattering and bound timelike orbits matters for the interpretation of these coordinates \cite{PG13}. The group law on the curve determines which fractions can occur, and monotonicity selects the real trajectory.

\section{The fraction increases up to the capture threshold}
Let $U_s(x)=x^2-x^3+sx^4$. The first positive root of $2-3x+4sx^2$ is
\[
 x_c=\frac{4}{3+\sqrt{9-32s}}\in[2/3,1],\qquad
 w_c(s)=U_s(x_c).
\]
In particular $w_c(0)=4/27$. For $0<w<w_c(s)$ there is a unique root $\rho$ of $U_s(x)=w$ in $(0,x_c)$ and another root $-\ell$ in $(-\infty,0)$. All the roots are simple. Indeed, if $s>0$ the second positive critical point is $\ge 2$ and there $U_s(x)=x^2(2-x)/4\le 0$. The minimum at that point gives rise to two further positive roots of $f$. For $s=0$ there is just one further positive root.

\begin{prop}\label{prop:mono}
For each $s\in[0,1/4]$, the function $w\mapsto R(s,w)$ is a real analytic bijection with positive derivative from $(0,w_c(s))$ onto $(1/4,1/2)$. In particular, each level in this interval is a continuous graph over the whole of $[0,1/4]$, analytic in the interior.
\end{prop}
\begin{proof}
Write $J=\int_{-\ell}^0 dx/\sqrt{f(x)}$. Rescaling each arc by its corresponding root gives $H=I_s(\rho)$ and $J=I_s(-\ell)$, where
\[
 I_s(z)=\int_0^1
 \frac{dt}{\sqrt{(1-t^2)-z(1-t^3)+sz^2(1-t^4)}}.
\]
After factoring $1-t$ out of the radicand, the other factor is positive on $[0,1]$, including at $1$ because the root is simple. This gives local analytic dependence on the parameters and permits differentiation under the integral sign. For $0\le t<1$ we have
\[
 \frac{1-t^3}{1-t^4}\ge\frac34,\qquad 2s\rho\le\frac12.
\]
Thus $I_s'(z)>0$ on both branches. As $w$ increases, both $\rho$ and $\ell$ increase with strictly positive derivatives. It follows that $H'>0$, $J'<0$ and, since $R=H/(2H+2J)$, also $R'>0$.

As $w\to0^+$ both integrals tend to $\pi/2$. As $w\to w_c(s)^-$, the integral $J$ has a finite limit and $H$ diverges. Indeed, in $I_s(x_c)$ the radicand has a double zero at $1$ since $U_s''(x_c)<0$. Monotone convergence gives the infinite limit of $H$. The last assertion follows from the implicit function theorem, which also applies locally at the endpoints of the charge interval.
\end{proof}

\paragraph{Behaviour near capture.}
If $A=-U_s''(x_c)/2>0$ and $\delta=w_c-w$, then
\[
 H=\frac{1}{2\sqrt A}\log(1/\delta)+O(1),\qquad
 \lim_{w\to w_c^-}(1/2-R)\log(1/\delta)=\sqrt A\,J(w_c).
\]
Indeed, in a left neighbourhood of $x_c$ take $v=\sqrt{w_c-U_s(x)}$. There $-dx/dv=1/\sqrt A+O(v)$. The leading integral between $\sqrt\delta$ and a fixed $v_0>0$ is $\operatorname{arcosh}(v_0/\sqrt\delta)/\sqrt A$. The error term and the remaining part are bounded. The second formula follows by writing $1/2-R=J/(2H+2J)$.

\paragraph{The arc as a difference.}
On the smooth projective model of $y^2=f(x)$ fix $P_\pm=(0,\pm\sqrt w)$ and $T=(\rho,0)$. All three points belong to the oval in \eqref{eq:def}. Take $P_+$ as the origin. Integrating the regular differential $dx/y$ identifies this component with $\R/\Omega\mathbb Z$. The period is primitive because the oval is traversed once. The class of $T-P_+$ has coordinate $R$ in $\R/\mathbb Z$ for the orientation given by $H$. Thus its order is the denominator of $R$ in lowest terms whenever this fraction is rational.

\section{A rational point determining twice the arc}
The turning point $T$ may require a field extension even when $s,w\in\Q$. To work over the parameter field we use the degree-two function $x$. The divisors of its fibres at $\rho$ and at zero are linearly equivalent, so
\begin{equation}\label{eq:double}
 2[T-P_+]=[P_--P_+]\quad\text{in }\operatorname{Pic}^0.
\end{equation}
In particular, we can study the double without extracting the root $\rho$.

\begin{lem}\label{lem:cubic}
Let $B=1/(4w)$ and let $D$ be the class $[P_+-P_-]$. After the real change of variable $y\mapsto y/\sqrt w$, the curve with origin $P_+$ and marked point $D$ admits the model
\begin{equation}\label{eq:cubic}
 E_{B,s}:\quad Y^2+B Y=X^3+2B X^2+B(B+s)X,
 \qquad D=(0,0).
\end{equation}
The class of $D$ on the circle has coordinate $-2R$ modulo one, up to the sign determined by orientation. Both the model and the point are defined over $\Q(s,w)$.
\end{lem}
\begin{proof}
With $p=1/x$ and $V=p^2y/\sqrt w$ we have $V^2=p^4-4Bp^2+4Bp-4Bs$. Take
\[
 X=\frac{V+p^2-2B}{2},\qquad Y=pX .
\]
Substituting $V=2X-p^2+2B$ and multiplying by $X/4$ gives \eqref{eq:cubic}. The generic inverse uses $p=Y/X$. The cubic is smooth, since an irreducible singular cubic would be rational and the original model has genus one. Thus the birational equivalence extends to the smooth models. At $P_+$ the function $X$ has a double pole, whereas at $P_-$ we have $X=-B/p+O(p^{-2})$. The images are the group identity and $(0,-B)$, respectively. Negating the second gives $D$. Moreover,
\[
 \frac{dX}{2Y+B}=\frac{dp}{V}=-\sqrt w\,\frac{dx}{y}.
\]
The constant factor cancels in the ratio. The assertion about the class of $D$ follows from \eqref{eq:double}.
\end{proof}

\paragraph{Necessity in Theorem~\ref{thm:main}.}
Suppose $R$ is rational and write $2R=a/N$ in lowest terms with $N>0$. The order of $D$ is $N=\operatorname{den}(2R)$, where $\operatorname{den}$ denotes the positive denominator in lowest terms. If $s,w$ are rational, Mazur's theorem \cite{M} allows the orders $1,\dots,10,12$. Since $1/2<2R<1$, we exclude $1$ and $2$ and obtain \eqref{eq:list}. We must distinguish the order of $D$ from that of $[T-P_+]$, which is $2N/\gcd(a,2)$. In \cite{PG05} the prescribed order is that of a quotient in the multiplicative group of a residue field, and the reduction of a different family of curves is studied.

\paragraph{Transcendence.}
If $s,w$ are algebraic, so are both endpoints and the differential. By Schneider's theorem \cite{Sch} in the form given in \cite[Theorem 20.2 and consequence, p.~159]{W}, the ratio of such an integral of the first kind to a period is either transcendental or in the endomorphism field. The intersection of that field with $\R$ is $\Q$, even in the presence of complex multiplication. This proves the last assertion.

\paragraph{Fixing the charge.}
If $s$ is algebraic, every rational fraction in $(1/4,1/2)$ selects a unique real $w$, which is algebraic. Indeed, if the denominator of twice the fraction is $N$, the condition $[N]D=0$ is algebraic in $w$ by \eqref{eq:cubic} and does not hold identically by strict monotonicity. In particular, for rational $s$ at most seventeen rational values of $w$ give rational fractions.
\section{Parametrisation and density of rational pairs}
The tangent at $D$ is $Y=(B+s)X$. Writing $Y'=Y-(B+s)X$ gives
\[
 (Y')^2+2(B+s)XY'+BY'=X^3+dX^2,\qquad d=2B-(B+s)^2 .
\]
If $d=0$, the tangent has triple contact and $\ord(D)=3$. The converse follows immediately from the chord law. If $d\ne0$, the substitutions $X=(B/d)^2 X_T$ and $Y'=(B/d)^3Y_T$ give the Tate normal form
\begin{equation}\label{eq:tate}
 Y_T^2+(1-c)X_TY_T-\beta Y_T=X_T^3-\beta X_T^2,\qquad
 \beta=-\frac{d^3}{B^2},\quad c=1-\frac{2(B+s)d}{B}.
\end{equation}
The point remains $(0,0)$. The inverse is rational. Indeed, we recover $h=d/B$ from
\begin{equation}\label{eq:inv}
 h=\frac{8\beta}{4\beta-(1-c)^2},\qquad
 B=-\frac{\beta}{h^3},\qquad s=\frac{1-c}{2h}-B,\qquad w=\frac{1}{4B}.
\end{equation}
The denominator in the formula for $h$ simplifies to $-8d^2/B$ in this chart.

\paragraph{Charts for exact orders.}
For $N\ge 4$ in $\Nset$ we use the following rational functions of $t$. In the last five rows we take $c=v(r-1)$ and $\beta=rc$.
\begin{center}
\begin{tabular}{ccl}
\toprule
$N$ & Coordinates & Values in terms of $t$\\
\midrule
$4$  & $(\beta,c)$ & $(t,0)$\\
$5$  & $(\beta,c)$ & $(t,t)$\\
$6$  & $(\beta,c)$ & $(t(1+t),t)$\\
$7$  & $(r,v)$ & $(t,t)$\\
$8$  & $(r,v)$ & $(t,(2t-1)/t)$\\
$9$  & $(r,v)$ & $(t^2-t+1,t)$\\
$10$ & $(r,v)$ & $(t^2/(t^2+t-1),t/(t+1))$\\
$12$ & $(r,v)$ & $((t^2+1)/(t(t+1)),(t^2-t+1)/t^2)$\\
\bottomrule
\end{tabular}
\end{center}
These are the equations of $X_1(N)$ in the affine charts of \cite[\S2.1]{DvH}. To check that they cover the required points, for $N\ge 6$ use $r=\beta/c$ and $v=c^2/(\beta-c)$. The denominators vanish at orders $4$ and $5$. For $N=6,7,8,9$ the respective conditions are $v=1$, $v=r$, $rv-2r+1=0$ and $v^2-v-r+1=0$. For orders $10$ and $12$ we pass to
\[
 \xi=\frac{v-r}{rv-2r+1},\qquad
 \eta=\frac{rv-2r+1}{v^2-v-r+1}.
\]
The denominators correspond to orders $8$ and $9$ once the preceding orders have been excluded. The equations are $\eta=\xi+1$ and $\eta=\xi$, respectively. Putting $t=\xi$ gives the last two rows by the inverse formulae
\[
 r=\frac{\xi^2\eta-\xi\eta+\eta-1}{\xi(\xi\eta-1)},\qquad
 v=\frac{\xi\eta-\eta+1}{\xi\eta}.
\]
Here $\xi\eta=1$ would require $v=1$, which has already been excluded. We always omit singular fibres, poles of the chart and specialisations of lower order.

\section{Realising all seventeen fractions}
Fix a fraction $a/(2N)$ in \eqref{eq:list} and a real charge parameter $0<s<1/4$. Proposition~\ref{prop:mono} gives a unique $w$ with this value, and Lemma~\ref{lem:cubic} gives exact order $N$. For $N\ge4$ the pair lies in the chart of the preceding section. Approximating its parameter by rationals, we obtain from \eqref{eq:inv} rational pairs still in the open scattering region. The order is preserved near the point, since the condition $[N]D=0$ holds throughout the family and the conditions for smaller orders dividing it are closed. By continuity, $R$ retains the same value in the finite set corresponding to $N$.

For $N=3$ it suffices to parametrise $d=0$ by $t=B+s$, with $B=t^2/2$, $s=t-t^2/2$ and $w=1/(2t^2)$. The same approximation argument applies. Continuity of the graphs at $s=0,1/4$ covers the endpoints by first moving the charge into the interior. This proves density and the sufficiency of \eqref{eq:list}. The argument does not require a rational $w$ for each prescribed rational $s$.

\paragraph{Certificates without quadrature.}
In \eqref{eq:cubic}, the point $D$ lies on the identity component and has abscissa zero. For $\ord(D)=N$ let
\[
 \mathcal A=\{X(kD):1\le k<N\}.
 \qquad\text{Then}\qquad
 a=N-1-\#\{z\in\mathcal A:z>0\}.
\]
Indeed, along the semicircle starting at the origin the abscissa decreases strictly from the pole to the first branch point. Negation identifies the two directions. Thus the distinct abscissae in decreasing order correspond to the distances $j/N$ from the origin for $1\le j\le\lfloor N/2\rfloor$. The distance of $D$ is $(N-a)/N$. Counting the strictly larger abscissae proves the formula and fixes the branch without approximating any period.

\begin{center}
\begin{tabular}{cll}
\toprule
$N$ & $R$ in increasing order & Corresponding parameters $t$\\
\midrule
$3$  & $1/3$ & $9/5$\\
$4$  & $3/8$ & $-1/17$\\
$5$  & $3/10,\ 2/5$ & $45/4,\ -1/13$\\
$6$  & $5/12$ & $-1/11$\\
$7$  & $2/7,\ 5/14,\ 3/7$ & $22/3,\ -2/13,\ 9/10$\\
$8$  & $5/16,\ 7/16$ & $6/41,\ 9/10$\\
$9$  & $5/18,\ 7/18,\ 4/9$ & $65/12,\ -1/5,\ 8/9$\\
$10$ & $7/20,\ 9/20$ & $-3/13,\ 8$\\
$12$ & $7/24,\ 11/24$ & $15/56,\ 8$\\
\bottomrule
\end{tabular}
\end{center}
For example, $N=4$ and $t=-1/17$ give $(s,w)=(2163/8704,2176/9261)$ and $R=3/8$. For $N=12$ and $t=8$, the point $D$ has order $12$, while $[T-P_+]$ has order $24$. Mazur's theorem applies here to the first of these points.

\paragraph{Rationality of the physical parameters.}
The preceding arguments impose rationality on $s,w$. Requiring $Q/M$ and $b/M$ to be rational imposes the additional condition that $s$ and $B=1/(4w)$ be squares of rational numbers. Two levels already give opposite answers to this question.

\begin{prop}\label{prop:physical}
On the graph $R=3/8$ the pairs with $Q/M,b/M\in\Q$ are dense, even if we use $0<s<1/4$ to approximate the endpoints. There are no such pairs on the graph $R=1/3$.
\end{prop}
\begin{proof}
Let $q=B+s$. In the physical region $B>1$, since $w_c(s)\le w_c(1/4)=1/4$ by monotonicity of $U_s$ with respect to $s$ on $[0,1]$ and the characterisation of the maximum on that interval. For order three, $q^2=2B$. If $B,s$ are rational, then $b/M=4\sqrt B=2\sqrt2\,q$ is irrational.

For order four we have $c=0$ in \eqref{eq:tate}, so $2qd=B$ and $B=2q^3/(4q-1)$. Put $\tau=\sqrt B/q>0$. The inverse formulae are
\[
 q=\frac{\tau^2}{4\tau^2-2},\qquad B=q^2\tau^2,\qquad
 s=\frac{\tau^2(4\tau^2-2-\tau^4)}{(4\tau^2-2)^2}.
\]
Thus each interior point of this graph gives a real point on $v^2=4\tau^2-2-\tau^4$. It suffices to approximate it by rational points on the same quartic. Indeed, the formulae preserve $c=0$, and the strict inequalities keep nearby points in the physical regime.

The change of variables $(X,Y)=(-\tau^2,\tau v)$ maps the quartic to
\[
 \mathcal C:\quad Y^2=X^3+4X^2+2X .
\]
The bounded component of $\mathcal C(\R)$ consists of the points with negative abscissa. The point $P=(-1,1)$ lies on it and has infinite order. To see this, observe that $2P=(1/4,7/8)$ reduces to $(2,0)$ modulo seven, a prime of good reduction. The reduction of $P$ has order four, so any finite order would be a multiple of four. However, the only rational point of order two is $(0,0)$ and duplication gives
\[
 X(2A)=\frac{(X(A)^2-2)^2}{4Y(A)^2}
\]
for $Y(A)\ne0$. No rational point can double to $(0,0)$.

The multiples of $2P$ are dense in the identity component, which is a circle. By translation the odd multiples of $P$ are dense on the other oval. All their abscissae are negatives of rational squares. Indeed, for a line $Y=mX+b$ the product of its three intersection abscissae, counted with multiplicities, is $b^2$. Apply this rule successively when adding $2P$, whose abscissa is a square, starting at $P$. Neither a vertical line nor a zero abscissa can occur since $P$ is not torsion. Thus the resulting points lift by $\tau=\sqrt{-X}>0$ and $v=Y/\tau$ and prove density on the required branch. Both endpoints belong to the closure by continuity.
\end{proof}

\section{The endpoints of the charge interval}
When $s=0$, the cubic $y^2=x^3-x^2+w$ admits another choice of origin, the point at infinity. Now $T$ has order two. The class $[T-P_+]$ is torsion precisely when $P_+$ is torsion under this new law. This allows us to impose rationality of $w$ before computing the order.

\begin{prop}\label{prop:schw}
If $w\in\Q$ and $0<w<4/27$, the only case in which $R(0,w)$ is rational is $w=1/8$, with $R=1/3$. The order of $P_+$ with the origin at infinity is then six.
\end{prop}
\begin{proof}
Put $B=1/(4w)>27/16$. The real change of variables $X=Bx$, $Y=B/2-B^{3/2}y$ takes the curve to the model
\[
 Y^2-BY=X^3-BX^2,\qquad P=(0,0)
\]
where $P$ is the image of $P_+$. The isomorphism may require a quadratic extension, but the model and $P$ are defined over $\Q$. The point lies on the oval that does not contain the origin. Since the component group has order two, any finite order of the point would be even. By \cite{M} it would be $2m$ for $1\le m\le6$. For this order we must have $V(mP)=0$ in the shifted coordinate $V=Y-B/2$. The chord and tangent law gives
\[
\begin{aligned}
 V(P)&=-B/2,& V(2P)&= B/2,& V(3P)&=(B-2)/2,\\
\end{aligned}
\]
\[
\begin{aligned}
 V(4P)&=-B(2B^2-4B+1)/2,\\
 V(5P)&=-B(B^3-5B^2+5B+1)/(2(B-1)^3),\\
 V(6P)&=(3B^4-10B^3+10B^2-4B+2)/(2(B-2)^3).
\end{aligned}
\]
The last three expressions are obtained by doubling $2P$, adding $P$ to $4P$ and doubling $3P$, respectively. The last requires $B\ne2$. The quadratic factor has discriminant $8$. The only rational candidates for the cubic are $\pm1$, and for the quartic the only candidate $>27/16$ is $2$, which gives the value $2$.

This leaves $B=2$, for which $2P=(2,2)$ and $3P=(1,1)$ in the coordinates $(X,Y)$. The second point is the turning point $T$ because the original roots are $(1-\sqrt5)/4$, $1/2$ and $(1+\sqrt5)/4$. Thus $P$ has order six and $T-P=2P$ has order three. The interval in Proposition~\ref{prop:mono} determines $R=1/3$.
\end{proof}

\paragraph{The opposite endpoint, $s=1/4$.}
With $z=4B=1/w>4$, the transformation $u=4(X+B)$, $v=8(Y+B/2)$ in \eqref{eq:cubic} gives
\[
 v^2=u^3-zu^2+zu,\qquad D=(z,z),\qquad L=D+(0,0)=(1,-1).
\]
Thus $L$ is torsion precisely when $D$ is torsion. The former point lies on the bounded oval because the smaller root of $u^2-zu+z$ exceeds $1$. For $z\in\Q$ it again suffices to consider the even orders $n\le12$. Let $p_n=\Psi_n(L)$ be the division polynomials of \cite[\S2]{St} evaluated at this point. Their initial terms are
\[
 p_1=1,\quad p_2=-2,\quad p_3=3+2z-z^2,\quad
 p_4=-4(1+3z-5z^2+z^3).
\]
By the division polynomial recurrence, for even $n$ we have $p_n/2\in\mathbb Z[z]$ and $p_n(0)=-n$ (the constant term for odd $n$ is $n$). Indeed, in $p_{2m}=(p_m/p_2)(p_{m+2}p_{m-1}^2-p_{m-2}p_{m+1}^2)$ the numerator before division by $p_2$ always contains two factors of even index. For an even index, if $p_n(z)=0$ then the numerator of $z$ in lowest terms divides $n/2$ by the rational root theorem. With $z>4$ the only remaining possibilities are $(n,z)=(10,5),(12,6)$. The same recurrence gives $p_{10}(5)\equiv1$ and $p_{12}(6)\equiv10\pmod{17}$. This completes the proof of Theorem~\ref{thm:main}.
\section{One third of the period and the level-six structure}
The level curve $R=1/3$ has a simple geometric interpretation. The condition $d=0$ of Section~4 is equivalent to $N=3$. With $q=B+s$ we obtain
\begin{equation}\label{eq:q}
 q=1+\sqrt{1-2s},\qquad w=\frac{1}{2q^2},\qquad \rho=\frac1q .
\end{equation}
Indeed, $B>1$ because $w<w_c(s)\le1/4$, and $s=q-q^2/2$ determines the stated branch. Conversely, $f(1/q)=0$ and $1/q\le 2-\sqrt2<2/3\le x_c$, verifying the turning point and admissibility of the entire family. Its minimum radius is $2Mq$.

\paragraph{Moving the origin to the turning point.}
Put $U=1/(x-\rho)$ and $V=yU^2$. The model is now $V^2=U^4 f(\rho+1/U)$, a cubic with $T$ at infinity. The coordinates $Z=(U+q)/q$ and $W=\sqrt2\,V/q$ give
\begin{equation}\label{eq:family}
 W^2=(1-2Z)^2-\frac2q Z^3,\qquad P_+\longmapsto (0,1).
\end{equation}
The tangent $W=1-2Z$ has triple contact. For rational $q$ we obtain a rational point of order three on this model. A rational point of order two exists precisely when the right-hand side has a rational root $z$. Thus in this family,
\[
 q=\frac{2z^3}{(1-2z)^2}.
\]
For instance, take $z\in\Q$ with $1\le z<3/2$, subject to the further restriction $1+1/\sqrt2\le q\le2$ on the resulting parameter. The sum of $(z,0)$ and $(0,1)$ has order six. The subgroup it generates determines a point of $X_0(6)$. The additional construction of a point of order two is necessary for this argument over $\Q$. The condition $R=1/3$ alone supplies the point of order three. For example, the parameter $q=9/5$ of Section~5 would require $10z^3-36z^2+36z-9=0$. Reduction modulo $11$ preserves the degree and gives a polynomial with no root. In that case the model has no rational point of order two.

\paragraph{The modular coordinate.}
Write $c=(2z-1)/(3-2z)$ and $\beta=c(1+c)$. The change of variables
\[
 X_T=\beta-c^2 Z/z,\qquad 2Y_T+(1-c)X_T-\beta=\beta cW
\]
transforms \eqref{eq:family} into \eqref{eq:tate}. By the group law in Tate normal form, the points of orders three and two map to $\pm 2(0,0)$ and $3(0,0)$, respectively. The two generators of the subgroup of order six differ by negation. In the coordinate $u=(8z-3)/9$, that is, $c=(9u-1)/(9-9u)$, we obtain
\[
 j=\frac{(1+12c+30c^2+12c^3+9c^4)^3}{c^6(1+c)^3(1+9c)}
 =\frac{\big((1+3u)(1+225u-405u^2+243u^3)\big)^3}
 {u(1-u)^2(1-9u)^6}.
\]
This is the map of \cite[\S5]{F}. With this same coordinate, the next two examples are studied arithmetically in \cite{PG02}. The poles of distinct orders $1,2,3,6$ fix the identification of the coordinates. For $z=1$ we obtain $u=5/9$ and $j=16384/5$. For $z=9/8$ we obtain $q=729/400$ and $u=2/3$. The real correspondences used here may change the quadratic twist of the rational model.

\section{The Schwarzschild deflection angle and verification}
When $w=1/8$, the impact parameter is $4\sqrt2 M$ and the outer turning point occurs at $4M$. Cruz, Olivares and Villanueva \cite[Eq.~(17) and \S2.1]{C} studied this case in connection with the golden ratio between the turning radii of two distinct branches. The calculation in Proposition~\ref{prop:schw} allows us to express the angle in terms of a complete integral. If $x_1<x_2<x_3$ are the roots, the substitution $x=x_1+(x_2-x_1)\sin^2\theta$ gives
\[
 \Omega=\frac{4K(m)}{\sqrt{x_3-x_1}},\qquad
 m=\frac{x_2-x_1}{x_3-x_1},\qquad
 K(m)=\int_0^{\pi/2}\frac{d\theta}{\sqrt{1-m\sin^2\theta}}.
\]
Here $m$ is the parameter, equal to the square of the modulus. Thus
\[
 \alpha=\frac{8}{3\sqrt{\sqrt5/2}}\,
 K\!\left(\frac{5+\sqrt5}{10}\right)-\pi
 \simeq 2{,}184100187728\ \mathrm{rad}.
\]
Indeed, if $F(\theta\mid m)$ denotes the integral of the same integrand up to $\theta$ and $\phi=(\sqrt5-1)/2$, the endpoint $x=0$ corresponds to $\sin\theta=\phi$. It follows that $F(\arcsin\phi\mid m)=K(m)/3$.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25934881}{10.5281/zenodo.25934881}. The archive README lists the scripts and gives the commands for reproducing the checks.

The accompanying program \texttt{verificar.py} runs with Python 3.9 or later and the standard library. For each of the seventeen entries in Section~5 it uses exact fractions to verify a witness $x\in(0,1)$ to the inequality $U_s(x)>w$, the order of $D$ and the position of its abscissa. It also checks the Schwarzschild and level-six formulae at rational specialisations. As an independent check it applies Simpson's rule to $I_s$ after setting $t=1-v^2$, with 2048 subintervals. The largest discrepancy observed for the seventeen fractions was less than $7\cdot
10^{-12}$. The proofs and the certification of the fractions are independent of that precision.

\paragraph{Open problems.}
Proposition~\ref{prop:physical} settles the variant with rational physical parameters for two levels. The other fifteen remain to be determined. In each chart one can study $B(t)=u^2$ and $s(t)=v^2$ simultaneously, restricting the real locus by the scattering inequalities. The existence of a rational point alone would not guarantee density.

\begingroup\small\raggedright

\endgroup
\end{document}